\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.44in,textheight=9.36in,top=.80in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs,mathtools}
\usepackage{tikz}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Line sections of a nowhere dense digit set},
 pdfsubject={A perturbed self-affine tile with normal addresses on line sections}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf1}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Line sections of a nowhere dense digit set\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\newcommand{\calP}{\mathcal P}
\newcommand{\ssum}{\sum_{i\ge1}}
\newcommand{\lf}{\lfloor}
\newcommand{\rf}{\rfloor}
\begin{abstract}
We assign a point in the plane to each infinite sequence of
digits from \(\{0,1,2,3\}\). Its two coordinates are weighted
sums of the same digits. We choose the weights so that the
resulting set has empty interior. Its intersection with the
vertical line where the first sum equals one has length
\(1/2\). No sequence representing a point on this line
contains the block \(330\).

Tilt the line even slightly about a point on it inside the
convex hull of the set. We prove that the new intersection
has positive length. For almost every point in this intersection,
\emph{every} sequence representing it contains \(330\) with
limiting frequency \(1/64\). In fact every block of \(m\)
digits occurs with frequency \(4^{-m}\) for every \(m\).
This holds on every nonvertical line crossing the interior
of the convex hull.

The vertical section that forbids \(330\) is, up to translation
and countably many points, the set of all subsums of
\(1/3,1/7,1/15,\ldots\) from Erd\H{o}s Problem~257.
\end{abstract}

\section{Drawing the subsums on a line}

Can infinitely many terms from the list
\[
                \frac13,\quad \frac17,\quad \frac1{15},\quad
                \frac1{31},\quad\ldots,\quad\frac1{2^i-1},\quad\ldots
\]
add up to a rational number? This is Erd\H{o}s Problem~257
\cite{problem}. The original list also includes \(1\), which
does not affect rationality.

Could the sum be \(1/2\)? We will draw the possible sums on
a vertical line, measuring height from a fixed starting point.
The target \(1/2\) then picks out a horizontal line. We embed
the vertical set in a larger set of points described by digit
sequences. This lets us compare the sequences on the two lines.
Whether the set contains the point where the lines meet
remains open.

\subsection{One sequence, two sums}

Start with one copy of each term in
\[
            1=\frac12+\frac14+\frac18+\frac1{16}+\cdots .
\]
Use this total as our horizontal coordinate. To move up
without moving sideways we need a change that preserves the
total. Split the half into two quarters. We now have no halves
and three quarters. We choose a second set of weights so this
split raises the height by \(1/3\), splitting a quarter raises it
by \(1/7\), and so on.

An \emph{address} is an infinite sequence \(s=(s_1,s_2,\ldots)\)
of digits from \(\{0,1,2,3\}\). The digit \(s_i\) counts copies
of \(2^{-i}\) in the first sum and of its new weight \(c_i\)
in the second. The horizontal coordinate \(T\) and height \(R\) are
\begin{equation}\label{set}
        T(s)=\ssum s_i 2^{-i},\qquad R(s)=\ssum s_i c_i .
\end{equation}
Start with \(c_1=1/2\). Removing a half subtracts \(c_1\)
from \(R\), and adding two quarters adds \(2c_2\). Thus
\(2c_2-c_1=1/3\), giving \(c_2=5/12\). Each exchange
determines the next weight.
Putting \(c_0=0\) includes our choice of \(c_1\) in the rule
\begin{equation}\label{carry}
                2c_i-c_{i-1}=w_i,\qquad w_i=\frac1{2^i-1}
                       \qquad (i\ge1).
\end{equation}
Since \(w_i=O(2^{-i})\), iteration gives \(c_i=O(i2^{-i})\).
Put \(E=\sum_{i\ge1}w_i\). Summing \eqref{carry} gives
\(\sum_{i\ge1}c_i=E\), so the address \(1,1,1,\ldots\)
represents \((1,E)\). In the table all later digits are one.

\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Exchanges made & Address & \(T\) & \(R-E\)\\ \midrule
None & \(1,1,1,1,\ldots\) & 1 & 0\\
Split the half & \(0,3,1,1,\ldots\) & 1 & \(1/3\)\\
Also split one quarter & \(0,2,3,1,\ldots\) & 1 & \(1/3+1/7\)\\
\bottomrule
\end{tabular}
\end{center}

For each \(i\ge2\), let \(a_i=1\) if we split the original
term \(2^{1-i}\) into two copies of \(2^{-i}\), and let
\(a_i=0\) otherwise. Put \(a_1=0\). Place \(i\) starts with one
copy, gains two if \(a_i=1\), and loses one if \(a_{i+1}=1\).
This explains the four digits. Even adjacent exchanges work
together, and absolute convergence allows infinitely many.
\begin{equation}\label{subsums}
      s_i=1+2a_i-a_{i+1},\qquad
      T(s)=1,\qquad R(s)-E=\sum_{i\ge2}\frac{a_i}{2^i-1}.
\end{equation}

\subsection{What changes when we tilt the line?}

Now allow \emph{every} address in \eqref{set} and call the
resulting set of points \(\calP\). By \eqref{subsums} a subsum
of \(1/2\) requires the same address to give \(T=1\) and
\(R=E+1/2\). These are the vertical and horizontal lines
of our opening question. To see how special the vertical
direction is, let us first tilt that line by a small amount.

Consider the lines through \((1,E)\) given by
\[
                 T+\alpha(R-E)=1 .
\]
At \(\alpha=0\) each exchange preserves the left side.
At any other \(\alpha\) the exchange at place \(i\) changes
it by \(\alpha w_i\). What happens to the digit frequencies as soon as
\(\alpha\) leaves zero?

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.92cm,y=2.16cm,font=\small]
\input{cover.tex}
\draw[black!60,->] (-.03,0) -- (3.13,0) node[right] {\(T\)};
\draw[black!60,->] (0,-.03) -- (0,2.05) node[above] {\(R-T\)};
\foreach \x in {0,1,2,3}{\draw (\x,.015)--(\x,-.015) node[below] {\(\x\)};}
\foreach \y in {0.5,1,1.5}{\draw (.01,\y)--(-.01,\y) node[left] {\(\y\)};}
\pgfmathsetmacro{\piv}{0.6066951524}
\draw[white,line width=2.7pt] (1,.01)--(1,1.94)
  ({1+(\piv-.01)/11},.01)--({1+(\piv-1.94)/11},1.94);
\draw[web,very thick] (1,.01)--(1,1.94) node[above right] {\(T=1\)};
\draw[cross,very thick] ({1+(\piv-.01)/11},.01)--({1+(\piv-1.94)/11},1.94)
  node[above left] {\(\alpha=1/10\)};
\foreach \dy in {0,0.33333333,0.47619048}{
  \filldraw[fill=black,draw=white,line width=.7pt] (1,{\piv+\dy}) circle (2.35pt);
}
\end{tikzpicture}
\caption{The three points in the table are marked from bottom to top.
The blue line is tilted about the lowest point. Plotting \(R-T\)
vertically reveals the gaps. Each green parallelogram encloses
all continuations after five digits.}
\label{pic}
\end{figure}

An address is \emph{normal} if each word of length \(m\) has
limiting frequency \(4^{-m}\) for every \(m\), counting overlaps.
In base two the corresponding frequency is \(2^{-m}\).
For example, a normal address contains \(330\) with frequency
\(1/64\). In \eqref{subsums} even \(33\) is impossible, since a
three requires \(a_i=1,\ a_{i+1}=0\). Section~\ref{model} shows
that \(330\) is impossible on the entire vertical section.

For every \(\alpha\ne0\) almost every point of the new section
has only normal addresses. We measure exceptions by length
along the line. The pivot \((1,E)\) is one exception, since it
keeps its all-one address. It lies inside the convex hull of
\(\calP\). Indeed, fixing all digits after the second at one and
letting \(s_1,s_2\) range over \(\{0,3\}\) gives the corners of
a parallelogram around it.

\newpage
\begin{theorem}\label{headline}
The compact set \(\calP\) has empty interior. Every line
\(\ell\) meeting the interior of its convex hull cuts \(\calP\)
in positive length. On each such section almost every point
has finitely many addresses.

\noindent (i) If \(\ell\) is nonvertical, every address of almost
every point of the section is normal.

\noindent (ii) If \(T=t\) on \(\ell\), the same holds when the
fractional part of \(t\) is normal in base two. Otherwise no
address on \(\ell\) is normal.

In either case the addresses on \(\ell\), read as
\(\sum_i s_i4^{-i}\), form a set of Hausdorff dimension \(1/2\).
\end{theorem}

Both lines for our target \(1/2\) therefore meet \(\calP\) in
positive length. The horizontal line \(R=E+1/2\) crosses the
interior of the hull because its height lies strictly between
the extremes \(0\) and \(3E\). Any address common to the
two lines would have to miss \(330\) altogether, putting the
intersection among the exceptional points on that horizontal
line.

\subsection{Why count all addresses?}

The word \emph{every} in (i) matters because two different
sequences can give the same point. On \(T=13/16\), for example,
a set of positive length consists of points with one address
beginning \(1003\) and another beginning \(0300\).
In fact these two prefixes give overlapping sets of positive
area, and in every direction an open interval of parallel lines
cuts the overlap in positive length. Yet on each section the
number of addresses has finite moments of all positive orders.
The points with infinitely many addresses have Hausdorff
dimension at most \(1-\eta\) for an absolute \(\eta>0\)
(Theorem~\ref{more}).

Why does a statement about typical sequences require so much
work? Drawing digits independently and uniformly almost surely gives a
normal sequence. But a prescribed line has probability zero. Even if
we construct a probability distribution on the addresses on
that particular line, a probability-zero family of addresses
might still cover a set of positive length. In particular,
sampling a normal address could conceal a nonnormal address
of the very same point. We will prove a counting formula
(Proposition~\ref{mult}) which gives equal weight to all
addresses of a typical point.

Our earlier work \cite[Proposition~12(i)]{normal}, with
\(b=k=2\), already decides when a given first coordinate
admits at least one normal address. We give a short proof using
two binary sequences. Here we also ask how much of the vertical section the
nonnormal addresses cover.
For comparison, Baker and Kong \cite[Theorem~1.1]{bk} fix a
block length and, for homogeneous systems with contraction
sufficiently close to one, obtain a coding of every interior
point with uniform frequencies at that length. Here we ask
for all lengths simultaneously on each prescribed section.

\subsection{A simpler set with the same leading terms}\label{guide}

Why should every line crossing the interior of the convex
hull meet such an irregular set in positive length? The exchange rule \eqref{carry}
suggests an approximation. Replacing \(w_i\) by \(2^{-i}\)
would make the vertical displacements ordinary binary weights.
One exchange could then be matched by making every later
exchange, since \(2^{-i}=\sum_{j>i}2^{-j}\). With the exact
weights even all the later exchanges fall short. These small
gaps will account for the empty interior.

To compare the two sets, solve the recurrence by multiplying it
by \(2^{i-1}\) and summing. We obtain
\[
   c_i=2^{-i}A_i,\qquad
   A_i=\sum_{j\le i}2^{j-1}w_j
      =\frac12\left(i+\sum_{j\le i}w_j\right).
\]
Replacing the partial sum by \(E\) gives the model weights
\(\bar c_i=2^{-i}(i+E)/2\), with
\(c_i-\bar c_i=O(4^{-i})\). The term \(E2^{-i}/2\) just adds
\(ET/2\) to the ordinate. Subtract it and the two weights at
place \(i\) are \(2^{-i}\) and \(i2^{-i-1}\). This is a
classical self-affine tile with collinear digits as studied in
\cite[Section~1]{alt}, with characteristic polynomial \(x^2-4x+4\).
The small changes from \(\bar c_i\) to \(c_i\) destroy the
interior. We need to know what survives on the lines.

Call the first \(n\) digits a prefix.
If \(T_{\rm tail},R_{\rm tail}\) denote the two sums beyond it,
then, by summing \(A_i-A_n\) in the opposite order,
\begin{equation}\label{tails}
 0\le T_{\rm tail}\le 3\cdot2^{-n},\qquad
 0\le R_{\rm tail}-A_nT_{\rm tail}
       \le 3\sum_{j>n}w_j
       \le\frac{3\cdot2^{-n}}{1-2^{-n-1}} .
\end{equation}
These are the parallelograms in Figure~\ref{pic}. Their slopes
increase with \(n\). When we remove a long prefix and rescale,
a line of any fixed finite slope becomes steep relative to
the model. This explains the special role of the vertical
direction. Sections~\ref{steep}--\ref{levels} use estimates on
steep lines to put the original weights back one at a time
and obtain positive length at every interior level.
Sections~\ref{mixsec} and~\ref{measure} then pass from digit
frequencies to statements about all addresses of almost every
point. In Section~\ref{arithmetic} we return to the question
of rational subsums.

\section{Vertical lines and a model tile}\label{model}

There are two ways to describe the horizontal sum \(T\).
One is the address \(s_1,s_2,\ldots\), which can use three
copies of a term. The other is the usual binary expansion
\[
               t=T=\lf T\rf+\sum_{i\ge1}d_i2^{-i}
                  \quad(d_i\in\{0,1\}),
\]
using the terminating expansion whenever possible.
Here \(\lf\,\cdot\,\rf\) denotes the integer part and
\(\{\cdot\}\) the fractional part. To pass from the first
description to the second, we carry pairs of copies one
place to the left. Each pair carried out of place \(i\)
reduces the second total by \(w_i\), with a whole unit at
place zero given second weight \(c_0=0\). We can therefore recover the original height if we know how
many carries occur at each place.

We can count these carries without starting at a last digit.
Measure the suffix from place \(i\) in units of \(2^{1-i}\).
Its fractional part is already fixed by \(T\), and its integer
part is how many whole units pass to the left. Denote this number by
\[
 C_i=\sum_{j\ge i}s_j2^{i-1-j}-\{2^{i-1}T\}.
\]
Thus \(0\le C_i\le3\), \(C_1=\lf T\rf\), and
\begin{equation}\label{states}
 s_i+C_{i+1}=d_i+2C_i,\qquad
 R=\sum_i c_i d_i+\sum_i w_i C_i .
\end{equation}
The first identity accounts for the digit at place \(i\)
after the carry arrives from the right. Multiply by \(c_i\)
and sum to obtain the second identity from \eqref{carry}.
For instance \(0,3,1,1,\ldots\) has \(C_2=2\)
and \(C_i=1\) elsewhere. The extra carry accounts for the
\(1/3\) in the second row of the table.

\subsection*{The line that encodes the subsums}
At \(T=1\) all \(d_i\) are zero and \(C_1=1\).
A carry zero or three forces all subsequent digits to be
zero or three respectively, since the suffix has its least
or greatest possible value. There are just countably many
such addresses. In every other case \(C_i=1+a_i\) for bits
\(a_i\) with \(a_1=0\). Equation~\eqref{states} then gives
exactly \eqref{subsums}. Thus the construction in the
introduction accounts for the entire section up to countably
many points. In fact \(330\) cannot occur in any address on this line.
If \(s_i=3\), the only possibilities for \((C_i,C_{i+1})\)
are \((2,1)\) and \((3,3)\). The first rules out a second
three at once, and the second forces threes forever. This
proves the exclusion announced in the introduction.

To compute the length we need the set left by the free
choices after place \(m\),
\[
       K_m=\left\{\sum_{i>m}a_iw_i:a_i\in\{0,1\}\right\}.
\]
It has length \(2^{-m}\) and contains no interval. Indeed
\[
        \sum_{j>i}w_j=\sum_{l\ge1}\frac{2^{-li}}{2^l-1}<w_i.
\]
Fixing the next bit therefore separates the two choices by
a gap. At depth \(n>m\) we have \(2^{n-m}\) disjoint covering
intervals of length \(\sum_{j>n}w_j\sim2^{-n}\). The covers
decrease to \(K_m\), giving the asserted length. For \(T=1\)
the ordinates are \(E+K_1\) up to the countable exceptions,
so their length is \(1/2\).

More generally, if \(T\) is dyadic, meaning an integer divided
by a power of two, all \(d_i\) eventually vanish. The same
argument excludes normal addresses and puts this section in
a countable union of points and translates of the \(K_m\).
By the Baire category theorem it contains no interval. The
density of the dyadic lines proves that \(\calP\) has empty
interior. Compactness follows from uniform convergence in
\eqref{set}.

\subsection*{The section at \(5/4\)}
In binary, \(5/4=(1.01000\ldots)_2\). Hence \(C_1=1\).
Apart from the countably many constant tails forced by a carry
zero or three from place three onwards, all \(C_i\) for \(i\ge3\)
are one or two. Substituting \(d_1=0,\ d_2=1\) in \eqref{states}
leaves exactly four possibilities,
\[
                 (C_2,C_3)=(0,1),(1,1),(1,2),(2,2).
\]
Every later choice of one or two is legal. Conversely these
bounded carries give \(T=5/4\) by telescoping. The four sets of
ordinates are disjoint, since at the first differing carry
the difference is at least \(w_i\), while all subsequent
differences together are smaller. Each set is a translate of
\(K_3\), giving length \(1/8\) for each of the four pieces.

\subsection{Two binary streams determine a state}

When the bits of \(T\) no longer terminate, the choices of
\(C_i\) need not be free. To handle their dependence, we first
solve a decoding problem for the simpler weights of
Section~\ref{guide}. Given the two coordinates, can we recover
the address one digit at a time?

For the model plane use columns \((2^{-i},i2^{-i-1})\).
Its second coordinate will be denoted by \(V\). Put
\(H(u)=\sum_{i\ge1}i2^{-i-1}d_i(u)\) on \([0,1)\), where the \(d_i\)
are binary digits. In the model \eqref{states} reads
\[
               V=H(\{t\})+\sum_i2^{-i}C_i .
\]
Since \(t\) is given, we can subtract \(H(\{t\})\) from \(V\).
Can we now read the \(C_i\) straight from the binary digits of
the difference? The split of the half already explains why
this fails. Its carry \(C_2=2\) puts two quarters in the sum,
which ordinary binary notation records as one half. We must
carry a second time. Let \(e_i\) be the binary digits of
\(\{V-H(\{t\})\}\), and denote the new carries by
\(Q_i=\lf\sum_{j\ge i}2^{i-1-j}C_j\rf\).
Outside the dyadic ambiguities,
\(2Q_i+e_i=C_i+Q_{i+1}\) and the states \((C_i,Q_i)\) are
\((0,0),(1,0),(1,1),(2,1)\), numbered 0 through 3.
Indeed the suffix after the first carry contributes between zero
and one, with the endpoints excluded for a nondyadic second stream.

Read from right to left. Suppose the next state is number 1,
so \((C_{i+1},Q_{i+1})=(1,0)\), and we see \(d_i=e_i=0\).
The second addition gives \(2Q_i=C_i\), leaving \((0,0)\)
or \((2,1)\). The first addition then gives \(s_i=2C_i-1\).
The first choice gives the illegal digit \(-1\), so we need
\((2,1)\), state number 3. This is the entry in row \(00\),
column 1 below. The table gives the current \emph{state}.
Once we know it, we recover the digit from \eqref{states}.
\begin{center}
\begin{tabular}{c|rrrr}
\toprule
\(d_i e_i\) &0&1&2&3\\\midrule
00&0&3&2&2\\
01&1&1&3&3\\
10&0&0&2&2\\
11&1&1&0&3\\\bottomrule
\end{tabular}
\end{center}
A compatible infinite chain always exists, by taking limits of
finite chains started arbitrarily far to the right. Summing the
equations recovers both real coordinates with integer parts \(C_1\)
and \(Q_1\) for \(t\) and \(V-H(\{t\})\), respectively.

An infinite sequence has no rightmost state. Try all four
possibilities at once. Suppose we read four horizontal zeros
and the second bits \(0,1,0,0\), listed in the order in which
we apply the table. The possible states change as follows.
\[
 \{0,1,2,3\}\xrightarrow{00}\{0,2,3\}
 \xrightarrow{01}\{1,3\}\xrightarrow{00}\{2,3\}
 \xrightarrow{00}\{2\}.
\]
Whatever happens farther to the right, the current state must
now be 2. We call any block that forces a single state a
\emph{reset}.
For any four prescribed \(d\)-bits at least one choice of four
\(e\)-bits resets the state. For the eight \(d\)-words
beginning with zero, listed in lexicographic order, the
following \(e\)-words work in order of application.
\[
   0100,\ 0100,\ 0011,\ 0010,\ 1100,\ 1100,\ 0011,\ 0010 .
\]
Complementing both strings reverses the state labels.
The script \texttt{checks/check.py} checks the table and resets.
With \(d\) fixed
and \(e\) uniform, the chance of no reset in \(k\) steps is at
most \((15/16)^{\lf k/4\rf}\). Thus almost surely every state is
uniquely determined by a finite part of the two streams to its right.

\subsection{The area measure}

The two fractional parts almost always determine their integer
parts and the address. To obtain an area formula, we need to
know how often each pair of fractions occurs when the address
digits are chosen independently with equal probabilities.
Let \(f_*\) be the indicator of the compact model set in the plane.
It is the density of the model point under independent uniform digits
\(s_i\). Indeed its columns are \(M^{-i}(1,0)^{\mathsf T}\), where
\[
                       M=\begin{pmatrix}2&0\\-1&2\end{pmatrix}.
\]
The four digit vectors represent all cosets of \(M\Z^2\) in \(\Z^2\).
Thus the uniform prefixes modulo \(\Z^2\) are uniform on
\(M^{-n}\Z^2/\Z^2\), by successive reduction, and tend to uniform
area modulo the lattice since \(\|M^{-n}\|\to0\).
Subtracting \(H(\{t\})\) from \(V\) preserves that uniform law.
The state construction selects exactly one lift, and one address,
for almost every pair of fractional coordinates. Partitioning into
unit squares proves the assertion.

\subsection{Positive length at each interior vertical cut}

A planar density gives slice information only for almost every
first coordinate. We need to start from any fixed one, even a
dyadic one. The first binary stream is then specified. We
will randomize the second stream and show that the resulting
ordinates still have a density when the weights are restored.

Fix a fractional horizontal argument \(u\), even a dyadic one, and
use its binary digits (terminating when possible) \(d\). Choose \(e\) uniformly and read
the unique state chain. The random sum \(V'=\sum_i2^{-i}C_i\)
has uniform fractional part. Restricted to any set of initial
states, its law has a density equal to the indicator of a subset of
\([0,2]\), since the fractional part fixes the integer part.
For all these densities \(g\), uniformly in \(d\),
\begin{equation}\label{vertmod}
        \|g(\cdot+\xi)-g\|_1\ll|\xi|^\epsilon,\qquad
        0<|\xi|\le1,\quad \epsilon=-\tfrac14\log_2(15/16).
\end{equation}
In fact refine binary intervals only while the initial state is
undecided. At depth \(r\) at most \(O(2^{(1-\epsilon)r})\) intervals
remain, by the reset estimate. The total number of earlier endpoints
is of the same order by a geometric sum. Take \(2^{-r}\asymp|\xi|\)
and charge the undecided intervals and the \(|\xi|\)-neighborhoods
of the endpoints.

Replace the weights of \(V'\) by \(w_i\) one at a time, starting
at one. At step \(n\), fix a carry prefix through \(n\). The allowed
tails are specified by the subset of states at \(n+1\) that make
the adjoining digit legal. Given an admissible tail, the prefix
fixes exactly one string of \(e\)-bits through \(n\), by successive
parities in \(2Q_i+e_i=C_i+Q_{i+1}\). Hence the contribution is
a translate of an indicator as above compressed by \(2^{-n}\)
in space, with the same density height. There are at most
\(4\cdot2^n\) prefixes by the backward maps. Each translate moves
by \(O(4^{-n})\), costing in total \(O(2^{-\epsilon n})\)
in \(L^1\) by \eqref{vertmod}. Thus \(\sum_i w_i C_i\) has a density.

So far we have fixed the fractional part of \(T\). The
integer part remains random. A uniform second stream alone
does not tell us how much mass lands on each of the three
lines \(T=u,u+1,u+2\). To find these shares, we generate the
same uniform stream another way. Write a digit as a pair of bits. Let \(A,B\) be
independent uniform numbers in \([0,1)\) with binary digits
\(a_i,b_i\), using fresh notation for these bits.
Then \(s_i=a_i+2b_i\) are independent uniform four-letter digits.
For our fixed \(u\) take \(B\) uniform and \(A=\{u-2B\}\). Direct
addition gives, almost surely,
\[
                 C_i=b_i+\ind_{\{2^i B\}>\{2^{i-1}u\}}.
\]
Indeed the second term is the overflow when adding the fractional
suffixes of \(A\) and \(2B\). It uses only bits of \(B\) strictly
after \(i\). Conditional on the tail after \(n\), the numerator of
the first \(n\) terms of \(V'\) in units \(2^{-n}\), modulo \(2^n\),
determines \(b_n,\ldots,b_1\) successively by parity. Each
residue thus occurs with probability \(2^{-n}\). The remaining
terms of \(V'\) depend only on the fixed tail, so modulo one we
get a uniform law on a translate of the mesh \(2^{-n}\).
Letting \(n\to\infty\) gives the uniform law on the circle,
as required for the preceding density argument. The state table remains valid at dyadic \(u\)
with the specified convention, since these carries are at most two.
For \(0<t<3\) with \(\{t\}=u\), the event \(A+2B=t\) has mass
\[
        h(t)=\tfrac12|[0,2]\cap(t-1,t]|>0 .
\]
Restricting the absolutely continuous ordinate law to this event
gives a positive submeasure on the desired vertical section.

\subsection{Which vertical lines admit normal addresses?}\label{vertlaw}

Write \(J_t=\{B\in[0,1):0\le t-2B<1\}\). We have just used
length on \(J_t\), of mass \(h(t)\), to sample addresses by
putting \(A=t-2B\). For a prefix \(P\) of length \(m\) with
first-coordinate sum \(t_P\), the mass of that prefix is
\begin{equation}\label{vertprefix}
                     2^{-m}h\big(2^m(t-t_P)\big).
\end{equation}
Indeed the prefix fixes the first \(m\) bits of both \(A\) and \(B\).
On removing those bits, their tails satisfy the same equation with
right side \(2^m(t-t_P)\), and lengths in \(B\) are scaled by
\(2^{-m}\). Endpoints of the binary intervals have zero length.

A normal address makes \((A,B)\) uniformly distributed under
simultaneous doubling modulo one. This is the frequency
test on dyadic squares, since the digit \(s_i\) records the pair
\((a_i,b_i)\). Neither coordinate then has an ambiguous expansion.
The map \((A,B)\mapsto A+2B\bmod1\) takes uniform area to uniform
length and commutes with doubling. Thus \(u=\{t\}\) must be
normal in base two.

Conversely, fix a normal \(u\). For almost every \(B\) in the
unit interval the pair \((u,B)\) is uniformly distributed under
doubling. Indeed fix two binary words of length \(m\), one in
each stream. The first occurs with frequency \(2^{-m}\).
Split its starting positions by residue modulo \(m\). In each
infinite class the tested blocks of \(B\) are disjoint, so by
the strong law the second word occurs at a proportion \(2^{-m}\)
of those positions. Finite classes contribute zero to the
limiting frequency. Intersect over all word pairs. The
area-preserving map \((u,B)\mapsto(u-2B,B)\) on the torus
commutes with doubling, giving normality for almost every
\(B\in J_t\). Section~\ref{measure} will transfer this conclusion
to length on the vertical line.

\newpage
\section{A uniform estimate on steep lines}\label{steep}

On a vertical line we held the horizontal bits fixed and chose
the second stream freely. A line of finite slope takes that
freedom away. Specifying \(T\) now fixes the height too.
But if the height varies fast enough, the second stream can
run through every four-bit word while the corresponding four
horizontal bits stay fixed. This gives us another way to find
a reset. The increasing slopes in \eqref{tails} suggest
where to look.

For a fixed slope \(\lambda\), project onto \(R-\lambda T\).
After a prefix of length \(n\), enlarge the tail by \(2^n\).
Its model ordinate is
\[
                    V+L_n t,\qquad L_n=(n+E)/2-\lambda .
\]
Thus even a fixed shallow line becomes steep in the model coordinates.
We need an estimate independent of how high up the line meets the tile.

\begin{lemma}\label{shift}
There are absolute \(L_0,\delta>0\) such that for \(L\ge L_0\),
\(r\in\R\) and \(|\xi|\le1\),
\[
 \int_0^3 |f_*(t,r-Lt+\xi)-f_*(t,r-Lt)|\,dt\ll|\xi|^\delta .
\]
Almost every point of the model set along each such line, measured in
\(t\), has a unique address.
\end{lemma}
\begin{proof}
Work on each horizontal unit interval, absorbing its integer part
into \(r\), and write \(u=\{t\}\). The two strings are now the bits
of \(u\) and the fractional part of \(r-Lu-H(u)\).
On a binary interval of depth \(j\), with \(v=\{2^j u\}\), we have
\begin{equation}\label{zoom}
       2^j(r-Lu-H(u))=\text{constant}-(L+j/2)v-H(v).
\end{equation}
Put \(M_j=L+j/2,\ l_j=\lf\log_2 M_j\rf-2\).
Subdivide to depth \(j+l_j\). On each cell the next four \(d\)-bits
after \(j\) are fixed for large \(L_0\), while \(M_j v\) sweeps
between four and eight turns. The oscillation of \(H(v)\) on this
cell is \(O((l_j+1)2^{-l_j})<1/1000\), by its series.

Choose a reset word for these four \(d\)-bits. Freeze \(H(v)\) at
one value in the cell. The affine part sweeps the central half of
the desired \(e\)-interval of length \(1/16\) at least once completely.
On a subinterval of relative length at least \(1/256\), the true
\(e\)-bits therefore give that reset. No earlier \(e\)-bits have to
be held fixed. Increase \(j\) by ten at a time. The next cells have
relative size at most \(1/1024\), so those fully inside the successful
interval occupy a fixed positive fraction of the parent.
Iterating on the remaining cells proves that the set with no reset
through \(k\) has length \(O(2^{-\delta_0 k})\) for an absolute
\(\delta_0>0\). The same argument from any fixed starting position
gives resets arbitrarily far out almost everywhere.

A reset tells us when we can stop reading. We must also know
whether moving the line by \(\xi\) changes any bits before
we stop. Crossing \(1/2\), for example, can change the very
first bit however small the move. To bound the frequency of
such crossings, we show that for every interval \(I\)
on the circle of length \(2^{-l}\),
\begin{equation}\label{concentration}
        |\{u:\{r-Lu-H(u)\}\in I\}|\ll2^{-l/2}.
\end{equation}
Condition on the first \(s=\lceil\log_2 L\rceil\) bits of \(u\).
The remaining variation is bounded absolutely and the magnitudes
of the coefficients are \((L+i/2)2^{-i}\) for \(i>s\).
Keep every other bit up to \(s+l-5\), fixing the rest. Each retained
coefficient exceeds the sum of all later retained ones by at least
a third of itself, since successive ratios are at most \(1/3\)
for large \(L_0\). Their possible sums are separated by more than
\(2^{-l}\). Only boundedly many integer translates can meet the
interval, proving \eqref{concentration}. This also removes the dyadic
exceptions for the second stream and proves uniqueness.

If \(2^{-l-1}<|\xi|\le2^{-l}\), take \(k=\lf l/4\rf\).
Changing the ordinate by \(\xi\) preserves the integer part and
the first \(k\) bits of the second stream outside a set of length
\(O(2^{k-l/2})\) by \eqref{concentration}. Except for the additional
reset error, both streams give the same initial state, so agree on
membership in the tile. This proves the estimate.
\end{proof}

\section{Replacing the model columns}\label{replace}

The estimate just proved compares two parallel lines in the
model. We can use it to restore one coefficient at a time.
Once we know the digit at that place, changing the coefficient
moves the entire remaining piece by a fixed distance. Restoring
all later coefficients at once would make the displacement
depend on the unknown tail.

Fix \(\lambda\) and write \(b_i=c_i-\lambda2^{-i}\),
\(\bar b_i=\bar c_i-\lambda2^{-i}\).
Let \(f_n(t,r)\) be the density in the coordinates \((T,R-\lambda T)\)
with the first \(n\) coefficients \(b_i\) and the rest \(\bar b_i\),
under independent fair digits. Each prefix giving partial sums \(t_0,r_0\)
contributes
\begin{equation}\label{prefix}
        f_*\big(u,2^n(r-r_0)-L_n u\big),\qquad u=2^n(t-t_0).
\end{equation}
Indeed the prefix probability \(4^{-n}\) cancels the spatial
Jacobian. In particular these densities are integer valued.
By Lemma~\ref{shift}, for large \(n\) they are continuous in \(r\)
in the \(L^1(dt)\) norm. To sum the cost of the changes we must
count how many prefixes can reach a given line. The crude count
\(4^n\) would use up the factor \(2^{-n}\) from horizontal
compression and more.

\begin{lemma}\label{prefixcount}
For fixed \(C,\eta>0\), at most \(O_{\eta,\lambda,C}(2^{(1+\eta)n})\)
prefixes satisfy \(|r-r_0|\le C n2^{-n}\).
For a tail starting after \(m\) places, the same bound at relative
depth \(n\) holds uniformly for large \(m\), with tolerance
\(C(m+n)2^{-(m+n)}\) in original units.
\end{lemma}
\begin{proof}
Fix a large block length \(l\). Given the earlier digits, the
sum on a block starting at \(i\), in units \(b_i2^{1-l}\),
must lie in an interval of bounded length. Indeed all later terms,
including the allowed final error, have size \(O((i+l)2^{-i-l})\)
for a complete block, and \(b_i\asymp i2^{-i}\) for large \(i\).
The bound in these units may depend on \(C,\lambda\), but is independent
of \(l\) once \(i\) is sufficiently large in terms of \(l,\lambda\). At fixed \(l\) the normalized
coefficients converge to \(2^{l-1},\ldots,1\). Thus, increasing
the interval by two units, only boundedly many integer sums are possible.
Each has at most \(2^l\) representations, by choosing one of the two
digits of required parity from the right, subtracting and dividing by two.
Choose \(l\) large enough to absorb the constant per block into
\(2^{\eta l}\). The initial and last incomplete parts cost a fixed
factor. The argument is unchanged for a late start.
\end{proof}

\begin{proposition}\label{density}
The planar law has a density \(f(t,r)\) in the projected coordinates,
H\"older continuous in \(r\) as a map into \(L^1(dt)\).
For each \(r\) this density is supported up to null sets on the actual
section and is integer valued almost everywhere in \(t\).
The projected density \(p(r)=\int f(t,r)\,dt\) is continuous.
\end{proposition}
\begin{proof}
Use \(n\)-digit prefixes for both \(f_{n-1}\) and \(f_n\).
The refinement identity holds in \(L^1(dt)\) for every \(r\),
since both versions are continuous for large \(n\) and agree
almost everywhere. The change in the ordinate at each prefix
in scaled units is \(2^n O(4^{-n})=O(2^{-n})\).
By Lemma~\ref{shift} the cost in \(L^1(dt)\) per prefix is
\(O(2^{-n}2^{-\delta n})\). Only prefixes within \(O(n2^{-n})\)
of \(r\) can contribute, since the tail lies in that range.
Lemma~\ref{prefixcount} with \(\eta=\delta/2\) gives
\[
                  \sup_r\|f_n(\cdot,r)-f_{n-1}(\cdot,r)\|_1
                         \ll_\lambda 2^{-\delta n/2}.
\]
This proves uniform convergence to a continuous function with values
in \(L^1\). For a translation of size between \(2^{-2n-2}\) and
\(2^{-2n}\), the same estimates for \(f_n\) and the two tails give a
H\"older bound. Integer values persist by subsequence convergence
for each fixed \(r\). Bounded support and convergence of the random
sums identify the density. Every approximate point lies within
\(O(4^{-n})\) vertically of an actual point at the same \(t\).
Testing on closed intervals disjoint from the desired compact
section proves the support assertion.
\end{proof}

Two consequences will be useful. First, let \(p_m\) denote the density
of \(2^m\sum_{i>m}b_i s_i\). Uniformly for large \(m\),
\begin{equation}\label{rescaled}
 \sup_z\left|p_m(z)-\int f_*(t,z-L_m t)\,dt\right|
                                      \ll_\lambda 2^{-\delta m}.
\end{equation}
At relative step \(n\) the cost per prefix in the preceding proof
is \(O(2^{-n}2^{-\delta(m+n)})\), and the uniform count of
Lemma~\ref{prefixcount} sums these costs. Second, the argument applies
with any fixed initial digits prescribed, yielding continuous
subdensities. Any finite prefix decomposition of these subdensities
holds at every level by continuity.

\section{Why every interior level has positive density}\label{levels}

Continuity of a projected density still allows zeros.
We first show that the density of a sufficiently late tail is
positive away from its ends. The reason is geometric. A steep
line through the model sweeps nearly vertically through it, so
its rescaled intersection length should approach that of a
vertical section. We must justify this even at the discontinuities
of the binary digits. We then use the early digits to bring
any prescribed interior level into such a tail.

\begin{lemma}\label{trapezoid}
As \(L\to\infty\), uniformly in \(z\),
\[
           L\int f_*(t,z-Lt)\,dt=h(z/L)+o(1),
   \qquad h(x)=\tfrac12|[0,2]\cap(x-1,x]|.
\]
\end{lemma}
\begin{proof}
The left side is \(\int_0^3 f_*((z-v)/L,v)\,dv\).
We justify taking limits even at a dyadic first coordinate.
At each fixed \(x\), approach it from one side. Every finite
prefix of the \(d\)-digits stabilizes with that convention,
as does the limit of \(H\) by uniform convergence. For almost
every \(v\), the integer part and each finite prefix of the
second stream then stabilize. The limiting streams have a reset
by Section~\ref{model}, so on generic approaching points a finite
test decides the initial state. This gives a one-sided limiting
indicator. Outside the horizontal range it is zero.

The two limits agree almost everywhere in \(v\). Indeed the
unnormalized model law at \(x=A+2B\), tested against a continuous
function \(g\) of the ordinate, is
\[
       \int_0^1 \ind_{0<x-2B<1}\,
             g\big(H(x-2B)+2H(B)\big)\,dB .
\]
It varies continuously in \(x\) by dominated convergence, since
the possible jumps affect only countably many \(B\). It agrees for
almost every \(x\) with \(\int g(v)f_*(x,v)\,dv\). Approaching
from either side through such \(x\) identifies both limiting
indicators and their integral \(h(x)\), also at the outer endpoints.

For any sequence with \(z/L\to x\), apply this conclusion at almost
every \(v\). The exceptional stream coordinates on each approaching
line are null by \eqref{concentration}, and exact hits of \(x\)
cost at most one \(v\) per line. Dominated convergence proves the
limit. Compactness gives uniformity, since outside a fixed bounded
range of \(z/L\) both sides vanish for large \(L\).
\end{proof}

By \eqref{rescaled} we now have
\begin{equation}\label{taildensity}
              \sup_z|L_m p_m(z)-h(z/L_m)|\longrightarrow0.
\end{equation}
This gives positive density well inside every sufficiently late tail.
The early coefficients could still leave holes, especially when
the slope almost cancels one of them. The following uniform margin
is what permits all real slopes.

\begin{lemma}\label{overlap}
For every finite \(\lambda\) and \(i\ge1\),
\[
                      |b_i|\le\tfrac83\sum_{j>i}|b_j|.
\]
\end{lemma}
\begin{proof}
Put \(\Delta_j=A_{i+j}-A_i,\ u=\lambda-A_i\). The increments
of \(\Delta_j\) lie between \(1/2\) and \(2/3\).
We need \(\sum_{k\ge1}2^{-k}|\Delta_k-u|\ge3|u|/8\).
This holds at \(u\le0\), and the difference is linear between
successive knots on the positive axis. At \(\Delta_j\) the left
side is at least
\[
        \tfrac12\sum_{k\ge1}2^{-k}|k-j|
       =\tfrac12(j-2+2^{2-j})\ge j/4\ge3\Delta_j/8 .
\]
The middle inequality follows directly at \(j=1,2,3\) and from
\(j-2\ge j/2\) thereafter.
\end{proof}

Reflect \(s_i\) to \(3-s_i\) at negative coefficients, translating
the range by a constant. The four open ranges of possible residuals
cover the entire open interval between the two extremal sums at
each step, since the ratio in Lemma~\ref{overlap} is strictly below
three. More explicitly, for \(a=|b_i|\) and \(B=\sum_{j>i}|b_j|\)
the intervals \((da,da+3B)\), \(0\le d\le3\), cover \((0,3a+3B)\).
Thus an interior level stays interior through any fixed prefix length.

Eventually \(b_i>0\), with \(\rho_i=b_i/\sum_{j>i} b_j<1\)
tending to one, by strict increase of \(A_i\).
In units of the remaining weight sum, a residual \(u\) is updated
to \((1+\rho_i)u-\rho_i s_i\). Below \(1/2\) choose zero until the
residual enters \([1/2,5/2]\). Above \(5/2\) use the reflected rule.
Inside this interval the four choices let us stay there, since
the translated intervals of width two overlap and cover the needed
range. Hence for arbitrarily large \(m\) the required normalized
tail argument is \(z=u(L_m+O(1))\) with \(1/2\le u\le5/2\).
By \eqref{taildensity} its density is positive. Its contribution to
\(p(r)\) is \(2^{-m}p_m(z)>0\). Therefore every interior level has
positive density. Proposition~\ref{density} gives positive length.
The levels strictly between the extrema are exactly the lines
meeting the interior of the convex hull, since the first two columns
are independent.

\section{Normal addresses at a prescribed level}\label{mixsec}

Fix a finite slope and an interior level \(r\). For a finite digit
prefix \(P\), define \(\nu_r(P)\) to be its projected subdensity
at \(r\) divided by \(p(r)\). The prefix identities following
Proposition~\ref{density} give a consistent probability on addresses,
supported on that exact level. Its first-coordinate distribution
has density \(f(t,r)/p(r)\). Indeed the same identities hold for
the section densities in \(L^1(dt)\), and the horizontal width of
a prefix of length \(n\) is at most \(3\cdot2^{-n}\). Testing
continuous functions by one value per prefix proves the assertion.

A long prescribed prefix can constrain the very next digit.
We leave a short stretch of digits unspecified and ask whether
a block beyond it still feels that constraint. In the model,
a steep line crosses many binary intervals of the second stream
while the first stream barely changes. This will give the two
streams nearly independent initial bits after the intervening
stretch. A reset then converts those bits into nearly uniform
address digits.

The two block lengths below serve different purposes. We leave
\(j\) places free so that a reset can decide membership in the
model tile before the test begins. The chance of missing a reset
decays exponentially in \(j\), so a large multiple of \(\log n\)
gives a power saving. We test only \(m\) digits so there is room
for another reset while the two streams still look independent.

\begin{proposition}\label{mix}
For an absolute sufficiently large \(A\), put
\(j=\lceil A\log_2 n\rceil,\ k=n-j,\ m=\lf(\log_2 n)/40\rf\).
Let \(P\) range over the first \(k\) letters, and \(B\) over the
blocks at places \(n+1,\ldots,n+m\), leaving the intervening
letters free. For an absolute \(c>0\),
\[
       \sum_{P,B}|\nu_r(P,B)-4^{-m}\nu_r(P)|\ll_{\lambda,r}n^{-c}.
\]
\end{proposition}

\begin{proof}
We first work on a model line with measure \(f_*(t,z-Lt)\,dt\)
where \(L=L_k\asymp n\), uniformly in \(z\).
Its mass is at most \(3/L\) by vertical support.
We claim that the block after \(j\) letters has total absolute
error \(O(n^{-1-c})\) against this mass times the uniform law.

\subsection*{Intervals on which membership is decided}
Split each unit interval in \(t\) into binary cells of depth \(j\).
The quantity \(z-Lt-H(\{t\})\) varies there by
\(O((L+j)2^{-j})\). By \eqref{concentration} the measure within
this distance of the binary grid of depth \(\lf j/4\rf\) is
\(O(2^{j/4}\sqrt{(L+j)2^{-j}})\). Outside these points and a further
set of measure \(O(2^{-\delta_0\lf j/4\rf})\), a reset has decided
the initial state, with the same decision almost everywhere in
the cell. Retain a \emph{whole} cell if it contains a point
outside both exceptional sets at which the decision is positive.
The discarded cells that meet the tile in positive length contribute
only exceptional points up to a null set. Thus the replacement costs
\(O(n^{-3})\) in \(L^1\) for \(A\) large. Keeping whole cells
lets us use uniform length at the next step.

\subsection*{Fresh bits on a retained interval}
With normalized length on such a cell, \(v=\{2^jt\}\) is uniform.
By \eqref{zoom} the two streams after \(j\) start with the digits of
\[
            v,\qquad \{\alpha-(L+j/2)v-H(v)\}
\]
for a constant \(\alpha\).
Observe \(a=\lf(\log_2 n)/10\rf\) digits of each.
Divide \(v\) into cells of depth \(b=\lf(\log_2 n)/2\rf\).
The first string is fixed there. Freezing \(H(v)\) leaves an
affine function making \(\asymp n2^{-b}\) turns, so its fractional
part has total variation error \(O(2^b/n)\) against uniform measure,
by counting complete turns. Restoring \(H\) changes the observed
digits only within \(O((b+1)2^{-b})\) of the grid of depth \(a\).
Thus the joint error against two independent uniform strings is
\[
                        O(2^a(b+1)2^{-b}+2^b/n)=O(n^{-c_1})
\]
for an absolute \(c_1>0\).

With independent strings, the last half of these places resets the
state except with probability \(O(2^{-\epsilon\lf a/2\rf})\).
Start the backwards reading at an arbitrary terminal state.
For each next state, the four equally likely input pairs give the
four different digits \(s_i\), by the table and \eqref{states}.
Going backwards the digits are therefore independent and uniform.
On a reset in the last half, the first \(m\) of them agree with the actual reading
irrespective of the terminal state. The two error bounds and the
total retained length \(O(1/n)\) give the claimed model estimate.
Prefix events on any such line are represented by the corresponding
translated model pieces, since addresses are unique there almost
everywhere by Lemma~\ref{shift}.

\subsection*{Returning to the prescribed level}
Put \(N=n+m\). Change the coefficients after \(k\) to the model
coefficients. We bound the sum of absolute changes in unnormalized
densities over all length-\(N\) prefixes at our level.
Only \(O_{\lambda}(N2^N)\) prefixes matter, since the actual prefix
ordinate must be within \(O_\lambda(N2^{-N}+4^{-k})=O_\lambda(N2^{-N})\)
of \(r\). Every actual continuation of such a prefix lies in an
interval of this order about \(r\), and \(p\) is bounded. Divide
this mass bound by \(4^{-N}\).

Changing the terms past \(N\) costs \(O_\lambda(2^{-N}2^{-\delta N})\)
per prefix by \eqref{rescaled}, including the probability and scaling
factor \(2^{-N}\). Changing positions \(k+1,\ldots,N\) moves the
argument of the normalized tail by \(O(2^{N-2k})\), at cost
\(O_\lambda(2^{-N}2^{-\delta(2k-N)})\) by Lemma~\ref{shift}.
Both total errors are exponentially small in \(n\).
They also bound the errors after summing over any omitted positions.

Finally there are \(O_\lambda(k2^k)\) relevant prefixes through \(k\)
by the same mass argument. Apply the model estimate on each with
the factor \(2^{-k}\) from \eqref{prefix}. The total error is
\(O_\lambda(n^{-c})\) after decreasing \(c\) if necessary. Divide
by the fixed positive \(p(r)\) to conclude.
\end{proof}

To count occurrences of \(330\), for example, we test positions
\(n,n+1,n+2\). To show that the frequency settles down we
must also count pairs of occurrences. The preceding estimate
allows us to separate the two tests whenever there are enough
unobserved positions between them. The same argument works
with the positions spaced farther apart in the following way.

\begin{corollary}\label{affine}
Almost surely under \(\nu_r\), each prescription of digits
\(s_{l_i(n)}\) at \(d\) distinct integral affine maps \(l_i\)
of positive slope has frequency \(4^{-d}\). In particular
\(\nu_r\)-almost every address is normal.
\end{corollary}
\begin{proof}
Group equal slopes into fixed blocks, ignoring unused positions.
For large \(n\) the blocks for different slopes are separated by
more than the logarithmic buffer of Proposition~\ref{mix}.
Apply that estimate to the last block and then successively to
the earlier blocks. The total error at \(n\) is \(O(n^{-c})\),
with constants now also depending on the prescription.

In the second moment of the empirical frequency through \(M\),
discard indices below \(\sqrt M\) and pairs where any two blocks
from different trials are within a sufficiently large multiple of
\(\log M\). The latter number is \(O(M\log M)\), by fixing one
index and using positive slopes. On all remaining pairs the same
argument gives error \(O(M^{-c/2})\) from the product law.
The mean square deviation is thus \(O(M^{-c'})\) for some \(c'>0\).
Chebyshev and summation along \(M=\lf j^D\rf\) with \(Dc'>1\),
then interpolation using successive ratios tending to one,
give almost-sure convergence. Intersect over the countably many
prescriptions. This includes ordinary normality.

\end{proof}

\section{How much of a line can exceptional addresses cover?}\label{measure}

We have a law on the addresses of each section. We now compare
it to two geometric quantities. The first is the Hausdorff measure
of those addresses. The second is length on the line, counting a
point once for each address. A point represented twice, for example, contributes twice
to the second quantity. This is what allows us to account for
every address of almost every point.

Fix a line \(\ell\) as in Theorem~\ref{headline}. Write \(Y\) for the
coordinate held fixed at \(y\), and \(Z\) for the coordinate along
the line. Let \(D_\ell\) be the strings giving \(Y=y\). On this
set use the finite measure \(\sigma\) in the following table.
\[
\begin{array}{c|ccc|cc}
 \ell & Y & y & Z &\sigma& \sigma(D_\ell)\\ \hline
 R=\lambda T+r&R-\lambda T&r&T&p(r)\nu_r&p(r)\\
 T=t&T&t&R&\text{law from length on }J_t&h(t)
\end{array}
\]
In both rows the last column is positive. In the first row length
on the line is \(\sqrt{1+\lambda^2}\,dZ\), in the second it is \(dZ\).

\subsection{Measuring the strings}

How much of the line can one prefix cover? By \eqref{tails},
the points with a given prefix of length \(n\) lie in a strip
of vertical thickness \(O(2^{-n})\) and slope \(A_n\sim n/2\).
A vertical line can use the whole thickness. A line of fixed
finite slope \(\lambda\) crosses the strip in horizontal width
\(O(2^{-n}/|A_n-\lambda|)=O_\lambda(2^{-n}/n)\) for large
\(n\). These are the two scales in the covering costs below.

Give two distinct addresses distance \(4^{-n}\) if they agree
for exactly the first \(n\) places. A cylinder \([P]\) consists
of the addresses beginning with a given prefix \(P\).
We compute Hausdorff measure in this metric, taking the infimum of the sums
of \(g(\operatorname{diam} U)\) over countable covers by sets \(U\)
and then letting the allowed diameter decrease to zero. We can use cylinders throughout,
since any nonsingleton of diameter \(4^{-n}\) lies in a cylinder of
that diameter. Take \(g(0)=0\) and for small positive \(s\) put
\[
 g(s)=
 \begin{cases}
  \sqrt{s}/\log_4(1/s)&\text{on a nonvertical section},\\
  \sqrt{s}&\text{on a vertical section}.
 \end{cases}
\]

\begin{theorem}\label{gauge}
For every Borel \(F\subset D_\ell\) we have
\[
       \mathcal H^g(F)=
       \begin{cases}
         \sigma(F)&\text{if \(\ell\) is nonvertical},\\
         2\sigma(F)&\text{if \(\ell\) is vertical}.
       \end{cases}
\]
Reading addresses as base-four numbers gives comparable
\(g\)-measure. If \(\sigma(F)=0\), the points represented by \(F\)
have length zero on \(\ell\).
\end{theorem}

For comparison, Kempton \cite[Theorem~4.1]{kem} identifies normalized
Hausdorff measure with conditional probability on almost every
set of binary \(\beta\)-expansions when the Bernoulli convolution
has bounded density. We need a statement at every prescribed level
and a varying sequence of weights. We first localize the prefix
count in \cite[proof of Lemma~3.4]{kemcount} to each cylinder. Kempton
traces this argument to Peres via \cite[Appendix~C]{pw}.

\begin{proof}
Put \(a_n=n\) in the first row of the table and \(a_n=1\) in the
second. Then \(g(4^{-n})=2^{-n}/a_n\). Under the independent
uniform digit law let \(p_P\) be the continuous density of \(Y\)
with the measure restricted to \([P]\). By Section~\ref{mixsec}
or \eqref{vertprefix}, \(p_P(y)=\sigma([P])\), where we restrict
cylinders to \(D_\ell\) when applying \(\sigma\).

\subsubsection*{Null sets}
Fix \(P\). Count the length-\(n\) extensions of \(P\) meeting
\(D_\ell\), with \(n\ge |P|\) and \(n\ge1\). Each such cylinder
sends \emph{all} its addresses into \(|Y-y|\le C a_n2^{-n}\)
by \eqref{tails}. Here \(C\) depends on the
direction alone. If there are \(N_n(P)\) such cylinders, then
\[
 4^{-n}N_n(P)\le \int_{y-Ca_n2^{-n}}^{y+Ca_n2^{-n}}p_P(v)\,dv .
\]
Multiply by \(2^n/a_n\) and use continuity at \(y\). The resulting
covers give
\[
     \mathcal H^g(D_\ell\cap[P])\le 2C\sigma([P]).
\]
The same bound holds for every Borel subset of \(D_\ell\), by
decomposing relative open sets into disjoint cylinders and using
outer regularity.

For the image on the line, write \(U_n=\sum_{i\ge1}2^{-i}s_{n+i}\)
for the horizontal tail in enlarged units. After removing the first
\(n\) terms of \(R\), the corresponding enlarged ordinate equals
\(A_nU_n+O(1)\), by \eqref{tails}.
For two addresses in the same cylinder on a nonvertical line,
\((A_n-\lambda)\Delta U_n=O(1)\), where \(\Delta\) denotes their
difference. Since \(A_n\sim n/2\), their \(T\)-coordinates differ
by \(O_\lambda(2^{-n}/n)\). On a vertical line \(\Delta U_n=0\)
and their \(R\)-coordinates differ by \(O(2^{-n})\).
Thus the diameter of its image on the line is at most a
constant times its cost. This proves the null-set assertion.

\subsubsection*{The exact constant}
For an address in \(D_\ell\), let \(P_n\) be its first \(n\) digits.
On a nonvertical line let \(y_n\) be the partial sum of \(Y\) there.
Equations \eqref{rescaled} and \eqref{taildensity} give, uniformly,
\[
 \frac{\sigma([P_n])}{g(4^{-n})}
   = n p_n\big(2^n(y-y_n)\big)=2h(U_n)+o(1).
\]
Indeed \(2^n(y-y_n)=L_nU_n+O(1)\) and \(n/L_n\to2\).
Since \(\max h=1/2\), the ratio is at most \(1+o(1)\).
It approaches one along a subsequence for \(\sigma\)-almost every
address. By Corollary~\ref{affine} the word \(21\) occurs infinitely
often, and whenever it starts at \(n+1\), \(U_n\in[5/4,2]\).

On a vertical line the same ratio is exactly \(h(U_n)\) by
\eqref{vertprefix}. Its upper limit is \(1/2\) almost surely,
even for a nonnormal \(t\). Before restriction to \(J_t\), the
event \(C_i=1\) has probability \(1/2\) conditional on all bits
of \(B\) after \(i\), by the carry formula in Section~\ref{model}.
Hence these events are independent, by conditioning in increasing
order of the indices. Infinitely many occur almost surely, also
after restriction. For \(C_{n+1}=1\) we have \(1\le U_n<2\).

Write \(b=1\) or \(1/2\) for these respective upper limits.
The uniform bound \(\sigma([P_n])\le(b+o(1))g(4^{-n})\) gives
\(\mathcal H^g(F)\ge\sigma(F)/b\) by covering. For the other
direction take a relative open set \(O\supset F\). Beyond any
prescribed depth stop at the first cylinder contained in \(O\)
relative to \(D_\ell\) whose ratio is at least \(b-\epsilon>0\).
The stopped cylinders are disjoint and cover \(F\) apart from a
\(\sigma\)-null set, already shown to have zero cost. Their cost
is at most \(\sigma(O)/(b-\epsilon)\). Approximate \(F\) from
outside and let \(\epsilon\) decrease to zero.

Finally the base-four map is Lipschitz. Conversely an interval
of length between \(4^{-n-1}\) and \(4^{-n}\) meets at most three
closed level-\(n\) intervals. Their cylinder costs are comparable
to the cost of the interval, including at ambiguous endpoints.
This proves comparability in the real encoding.
\end{proof}

\subsection{Counting the addresses of a point}

Let \(M(z)\) count all addresses with \(Y=y,\ Z=z\), allowing
infinity. Two different addresses may agree for a long time.
We first count the prefixes reaching \(z\). As we increase the
length, any given finite list of distinct addresses eventually
has distinct prefixes. This explains why the integer densities
in the construction count addresses.
\begin{proposition}\label{mult}
For every Borel \(F\subset D_\ell\) we have
\[
           \sigma(F)=\int\#\{s\in F:Z(s)=z\}\,dz .
\]
In particular the image of \(\sigma\) under \(Z\) is \(M(z)\,dz\).
Thus, given a typical point on the section, the normalized law
assigns equal probability to each of its addresses.
\end{proposition}
\begin{proof}
Write \(G_P\) for a nonnegative Borel version of the density of \(Z\) from the restriction of
\(\sigma\) to \([P]\). It exists since the full image has a
density, by Sections~\ref{model} and~\ref{mixsec}. We compare
each \(G_P\), for \(|P|=n\), with an indicator \(I_P\) obtained
by using the model after place \(n\). The important estimate is
\begin{equation}\label{oneper}
            \sum_{|P|=n}\|G_P-I_P\|_1\ll_\ell 2^{-\tau n}
\end{equation}
for an absolute \(\tau>0\). The implied constant can be taken
uniform in the level at fixed direction. We need the errors before summing the
densities, since overlaps can conceal how many prefixes occur.

For a nonvertical line \(I_P\) is exactly \eqref{prefix} at the
chosen level. In the proof of Proposition~\ref{density}, changing
column \(j>n\) costs \(O_\lambda(2^{-\delta j/2})\) even when
we add the norms separately over length-\(j\) prefixes. Grouping
them by their first \(n\) digits can only decrease this cost.
The limiting subdensity for each \(P\) is \(G_P\) by the
continuous-test argument at the start of Section~\ref{mixsec}
applied within \(P\). Summing over \(j>n\) gives \eqref{oneper}.

On a vertical line keep \(\sum_i c_i d_i\) fixed in \eqref{states}
and replace \(w_i\) by \(2^{-i}\) for \(i>n\). Given \(C_1=\lf t\rf\),
the prefix \(P\) fixes \(C_1,\ldots,C_{n+1}\) and conversely.
The carry-prefix calculation in Section~\ref{model} gives an
indicator \(I_P\). The tail state must have the prescribed
\(C_{n+1}\), and compression by \(2^{-n}\) cancels the probability
of the required \(e\)-prefix. Impossible prefixes give zero.
At each later step \(j>n\) the bound \(O(2^{-\epsilon j})\)
there sums the costs over carry prefixes through \(j\).
These already determine \(P\), so grouping and summing proves
\eqref{oneper} also in this case.

For each fixed \(P\), refining to depth \(m\to\infty\) shows that
the sum of \(I_Q\) over length-\(m\) extensions \(Q\) of \(P\)
converges in \(L^1\) to \(G_P\), by \eqref{oneper}. Thus \(G_P\) is integer valued almost everywhere.
Its positive set agrees up to a null set with
\(Z(D_\ell\cap[P])\). Indeed the measure is supported on this
compact image, and the addresses in \([P]\) mapping to the zero set
of \(G_P\) have zero \(\sigma\)-mass. Their image has zero length
by Theorem~\ref{gauge}.

Let \(M_n(z)\) count the different length-\(n\) prefixes of
addresses of the point. These counts are Borel sums of compact-set
indicators. For a single null set removed on the fixed line, all
prefixes satisfy the preceding conclusions. In particular,
\(M_n=\sum_{|P|=n}\ind_{G_P>0}\) almost everywhere.
For a nonnegative integer \(m\) and \(i\in\{0,1\}\),
\(0\le m-\ind_{m>0}\le |m-i|\). Applying this to \(G_P,I_P\)
and summing gives
\begin{equation}\label{prefixerror}
  0\le \int (G_{\varnothing}-M_n)\,dz
       =\|G_{\varnothing}-M_n\|_1\ll_\ell 2^{-\tau n}.
\end{equation}
The counts increase to \(M\), since any finite list of distinct
addresses is separated at some finite depth. Hence \(M=G_{\varnothing}\)
almost everywhere.

The same argument restricted to descendants of \(P\) identifies
\(G_P\) with the count inside \([P]\). Thus the formula holds for
finite unions of cylinders. Off a common null set all fibres are
finite. There the sets \(F\) with measurable counts satisfying
the formula form a monotone class, by domination by \(M\).
This gives the result for Borel sets, using completed Lebesgue
measure on the null set. Restricting also to \(Z\) in a Borel
set gives the conditional probability assertion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{headline}]
Positive length was proved in Sections~\ref{model} and~\ref{levels}.
Proposition~\ref{mult} gives finiteness almost everywhere.
When normality holds almost surely by Corollary~\ref{affine} or
Section~\ref{vertlaw}, Theorem~\ref{gauge} sends \emph{all}
nonnormal addresses to a set of length zero. The other verticals
have no normal address by Section~\ref{vertlaw}. Finally both
gauges give dimension \(1/2\), because each lies between
\(s^{1/2+\epsilon}\) and \(s^{1/2-\epsilon}\) for every
\(\epsilon>0\) and sufficiently small \(s\), and the measure
of the whole address set is positive and finite.
\end{proof}

\section{How many addresses can one point have?}\label{many}

Write \(M(x)\) and \(M_n(x)\) for the same counts at a point
\(x=(T,R)\) of the plane. We continue to consider lines through
the interior of the convex hull.

\begin{theorem}\label{more}
In every direction there is an open interval of parallel lines
on each of which a positive length of points have addresses with
both prefixes \(1003\) and \(0300\). On every section,
\[
       \int_{\ell\cap\calP} M(x)^p\,d\mathrm{length}(x)<\infty
              \quad(0<p<\infty),\qquad
       \dim_H\{x\in\ell:M(x)=\infty\}\le1-\eta
\]
for an absolute \(\eta>0\).
\end{theorem}

\subsection{Two addresses on a set of positive area}

On a dyadic vertical, once the horizontal bits stop, later
carries can range freely over one and two. Look for two
different prefixes that allow the same free tail. If their
heights are close enough, the two translates of the tail set
must overlap even after we account for its gaps.

Take the vertical cut \(T=13/16=(0.1101)_2\).
In \eqref{states} the first coordinate fixes the binary digits.
The two prefixes determine the following carries.
\[
\begin{array}{c|ccccc|c}
 P&C_1&C_2&C_3&C_4&C_5&\sum_{i=1}^5w_i C_i\\ \hline
 1003&0&0&1&2&2&1109/3255\\
 0300&0&1&0&0&1&34/93
\end{array}
\]
For either prefix we can choose every subsequent carry freely
from \(1,2\), since \(d_i=0\) for \(i\ge5\). Thus we have two
translates of the same binary tail set separated by \(27/1085\).
Each has length \(1/32\) by the nested covers in
Section~\ref{model}. The length of its hull satisfies
\[
 W=\sum_{i>5}w_i\le \frac1{32}+
      \frac{\sum_{i>5}4^{-i}}{1-2^{-6}}
      =\frac1{32}+\frac1{3024}.
\]
The union fits inside an interval of length \(W+27/1085\), so
the intersection has length at least
\[
       \frac1{32}-\frac1{3024}-\frac{27}{1085}
            =\frac{5657}{937440}>0.006 .
\]
Only the hull of the union was used to bound its length from above.

\subsubsection*{Why the overlap persists}
For a fixed prefix \(P\) we show that the indicator of its
geometric section is H\"older continuous in the level as a
function with values in \(L^1(dZ)\). By Proposition~\ref{mult}
this indicator is \(\ind_{G_P>0}\) almost everywhere.
Since the densities are integer valued, passing to indicators
cannot increase the \(L^1\) difference. For nonvertical lines
the proof of Proposition~\ref{density} already gives the required
estimate for \(G_P\) by restricting the sums to its descendants.

For verticals write \(G_{P,t}\) to display the level. We first
translate in the ordinate by \(\xi\). For \(n\ge |P|\) approximate
\(G_{P,t}\) by the indicators in \eqref{oneper} for its length-\(n\)
extensions. There are at most \(4\cdot 2^n\) nonzero contributions,
by the four states after \(n\) places and the \(2^n\) earlier
second-stream words. Each is compressed by \(2^{-n}\) in the
ordinate. By \eqref{vertmod}, for \(2^n|\xi|\le1\),
\[
 \|G_{P,t}(\cdot+\xi)-G_{P,t}\|_1
      \ll 2^{-\epsilon n}+(2^n|\xi|)^\epsilon .
\]
Here we use the vertical exponent \(\epsilon\) from the proof of
\eqref{oneper}. Taking \(n=\lf\tfrac12\log_2(1/|\xi|)\rf\) for
small \(\xi\) gives \(O_P(|\xi|^{\epsilon/2})\), uniformly in \(t\).

Now couple two levels \(t,t'\) using the same \(B\) in
Section~\ref{vertlaw}. Write \(d=|t-t'|\). The intervals
\(J_t,J_{t'}\) differ on length \(O(d)\). On their common part,
\(t-2B\) and \(t'-2B\) have the same first \(m\) bits except on
length \(O(2^m d)\), by counting dyadic boundaries.
When the bits agree and \(m\ge|P|\), the prefix test agrees and
the ordinates differ by \(O(m2^{-m})\).
Smooth both densities with a smooth probability kernel supported
on \([-a,a]\), obtained by dilation from a fixed kernel. Its
derivative has \(L^1\) norm \(O(1/a)\). Translating a copy of
this kernel between the two ordinates and integrating over \(B\)
therefore gives
\[
 \|G_{P,t}-G_{P,t'}\|_1\ll_P a^{\epsilon/2}+d+2^m d+m2^{-m}/a .
\]
The first term pays for smoothing by the translation estimate.
Use \(m=\lf\tfrac12\log_2(1/d)\rf\) and \(a=d^{1/4}\) for
small \(d\). This proves the assertion even across dyadic levels.

The intersection length is now continuous in each parallel family,
by applying the indicator estimate to both prefixes.
Thus the overlap persists on an interval around \(13/16\).
The two compact planar prefix images consequently overlap in
positive area. By Fubini in any other direction some interior
level cuts that same overlap in positive length. Continuity gives
the required open interval of levels.

\subsection{Only polynomially many prefixes at one point}

Splits after a long prefix are rare in length by
\eqref{prefixerror}. But how many addresses can a single
split conceal? There is a natural scale for this question.
Replacing \(w_i\) by \(2^{-i}\) beyond place \(n\) changes
the height by \(O(4^{-n})\), the size of a bounded number of
binary units at place \(2n\). So if we know the height and
the first \(n\) digits, the next \(n\) places can give only
boundedly many different rounded totals. We will recover the
digits from such a total and one final carry.

Fix a point and a prefix of length \(n\) reaching that point.
The first coordinate determines the \(d_i\). With the prefix,
\eqref{states} gives the carries through \(C_{n+1}\). The second coordinate then fixes
the value of \(2^{2n}\sum_{i>n}w_i C_i\). Subtract the integer
\[
                   V_n=\sum_{i=n+1}^{2n}2^{2n-i} C_i .
\]
The remainder is nonnegative and at most
\[
 3\cdot 2^{2n}\left(\sum_{i>2n}2^{-i}
       +\sum_{i>n}\frac{4^{-i}}{1-2^{-n-1}}\right)
     =3+\frac1{1-2^{-n-1}}<5 .
\]
Thus there are at most five possible integers \(V_n\). For
each, choose \(C_{2n+1}\) from \(0,1,2,3\). Working backwards,
\(0\le d_i+2C_i-C_{i+1}\le3\) permits at most two consecutive
carries, and the parity of the current integer selects at most
one. Subtract that carry and divide by two. This recovers the
entire block including in the terminating cases. Hence
\[
              M_{2n}\le20M_n,\qquad M_n\le80 n^{\log_2 20}
                     \quad(n\ge1),
\]
by monotonicity and \(M_1\le4\).

On a fixed section the set where \(M>80 n^{\log_2 20}\) has
length \(O_\ell(2^{-\tau n})\), by \eqref{prefixerror} since
\(M-M_n\) is at least one there. Summing over successive
thresholds gives every finite moment in Theorem~\ref{more}.

\subsection{The points with infinitely many addresses}

To bound Hausdorff dimension we need short interval covers.
A small total length alone gives no control over the number of
intervals. We construct the covers by detecting where two addresses
can first differ.

On a nonvertical line discard the countable set of points with
dyadic \(T\). On a vertical line discard the images of addresses
with any carry three, which forces a constant suffix. All
remaining carries lie in \(\{0,1,2\}\).
A point with infinitely many addresses has arbitrarily late
splits, meaning that two addresses agree through \(n\) digits
but differ at \(n+1\). Otherwise a fixed finite prefix would
determine the entire address.

Fix a prefix of length \(n\) and put \(k=\lf n/4\rf\).
For a realized tail the second stream of the model is obtained from
\[
                  W'=\sum_{i\ge1}2^{-i}C_{n+i}.
\]
We want to know its first \(k\) bits. In the enlarged
coordinates the error from rounding the weights is only
\(O(2^{-n})\). This leaves the bits unchanged unless we
are close to a multiple of \(2^{-k}\). Away from these
boundaries a reset will usually decide the next digit.
If \(W'\notin 2^{-k}\Z\), the four states in Section~\ref{model}
apply through tail position \(k+1\). Indeed the only extra
possibilities with carries at most two would have current carry
zero or two and all subsequent carries two. At or before position
\(k+1\) that would put \(W'\) on the excluded grid.
A reset among tail positions \(2,\ldots,k\) fixes the state at
position two from the two \(k\)-bit strings, regardless of the
later state. Applying the first map now fixes the first tail
digit. Thus we can rule out a split using finite data.

\subsubsection*{Nonvertical sections}
Use the enlarged coordinate \(u=2^n(T-t_P)\in[0,3]\), where
\(t_P,y_P\) are the prefix sums for \(T,R-\lambda T\).
The model identity for \(V\) and the tail error
\(2^n\sum_{i>n}O(4^{-i})\) give
\[
       |W'-W(u)|\ll2^{-n},\qquad
       W(u)=2^n(y-y_P)-L_nu-H(\{u\}).
\]
Divide each unit interval into cells of width \(2^{-n}\).
Within a cell the first \(k\) horizontal bits are fixed and the
oscillation of \(W\) is \(O_\lambda((n+1)2^{-n})\).
Suppose one point of the cell is farther in \(W\) than a
sufficiently large multiple of \((n+1)2^{-n}\) from the grid
\(2^{-k}\Z\), and the reference streams from \(u,W(u)\) there
give the required reset. Then every realized tail in that cell
has those same initial bits in both streams and avoids the grid.
No split is possible in the cell.

Consequently each cell allowing a split lies entirely, apart
from endpoints, in the union of the grid and reset exceptions.
For all large \(n\), \(L_n\ge L_0\). Equation~\eqref{concentration}
and the proof of Lemma~\ref{shift}, starting the reset search after
one place, bound their combined length by
\[
 O_\lambda\!\left(2^k\sqrt{(n+1)2^{-n}}+2^{-\delta_0 k}\right)
                          =O_\lambda(2^{-\kappa n})
\]
for some absolute \(\kappa>0\). Thus at most
\(O_\lambda(2^{(1-\kappa)n})\) cells are needed for this prefix.

\subsubsection*{Vertical sections}
The horizontal digits are now fixed. Use as free coordinate
\[
       W=2^n\left(R-\sum_i c_i d_i-\sum_{i\le n}w_i C_i\right).
\]
It ranges over a bounded interval and \(|W-W'|\ll 2^{-n}\).
Use cells of width \(2^{-n}\) in \(W\), with the same test.
The grid exception has length \(O(2^{k-n})\), and the reset
exception has length \(O((15/16)^{\lf(k-1)/4\rf})\) by the
four-bit calculation in Section~\ref{model}. Here we measure
the full reference cells by ordinary length, with no conditioning
on which tails occur. The same cell count follows after decreasing
\(\kappa\) if necessary.

In both cases the prefix count in Theorem~\ref{gauge}, with empty
initial prefix, gives \(O_\ell((n+1)2^n)\) possible prefixes.
Each cell gives an interval of length \(O_\ell(2^{-2n})\) on the
original line. For \(s>1-\kappa/2\) the sum of the \(s\)-powers
of all these lengths over \(n\) is bounded in the tail by a constant
times
\[
                  \sum_n(n+1)2^{(2-\kappa-2s)n}<\infty .
\]
This covers the points with arbitrarily late splits starting from
any depth. Restoring the countable exceptions proves
Theorem~\ref{more} with \(\eta=\kappa/2\).

\section{An arithmetic test on exceptional lines}\label{arithmetic}

In the opening construction we fixed \(T=1\) and varied the
height. Now fix a rational candidate \(q\) between \(0\) and
\(E-1\). The horizontal line \(R=E+q\) cuts the interior of
the convex hull since the extreme heights are \(0,3E\).
Theorem~\ref{headline} gives a positive length of points there,
almost all with only normal addresses. But no such address
can land on \(T=1\). How far can we relax the horizontal
coordinate while retaining the arithmetic question?

We can allow \emph{any} dyadic first coordinate, as long as
we exclude the addresses that end in an unbroken string of
ones. In \eqref{subsums} such a tail is what remains when
we make only finitely many exchanges.

\begin{corollary}
An infinite rational subsum exists if and only if some point of
\(\calP\) with dyadic \(T\) and \(R\in E+\Q\) admits an address
that is not eventually one.
\end{corollary}
\begin{proof}
Given an infinite rational subsum, discard \(w_1\) if necessary
and use \eqref{subsums}. This gives \(T=1\) and \(R\in E+\Q\).
If \(s_i=1\) eventually, then \(2a_i=a_{i+1}\) eventually,
forcing the bits to be zero from then on.

Conversely suppose all infinite binary subsums are irrational.
Then \(E\) is irrational. On a dyadic line a carry tail zero or
three gives ordinate rational or in \(3E+\Q\), respectively, by
\eqref{states}. Neither is allowed. The late \(C_i-1\) are thus
bits and their Lambert sum is rational after discarding the finite
initial part. They must vanish eventually, proving the assertion.
\end{proof}

Why can we exclude the unbroken tails of ones at our original
target? The half in the second coordinate has an even denominator,
so it is useful to keep track of powers of two in the first
coordinate as well. In the two-adic integers let
\(\beta=\sum_i 2^{i-1}w_i\), a unit. Since \(c_i-2^{-i}\beta\)
is two-adically integral, an eventually one address has
\[
             (R-E)-\beta(T-1)\in\Z_2
\]
by subtracting the all-one address. For fixed \(R-E\in\Q\)
this permits precisely one dyadic residue of \(T\) modulo one,
the negative-power part of \(\beta^{-1}(R-E)\). For example, at the proposed height \(E+1/2\) this residue
is \(1/2\), since \(\beta\) is a two-adic unit. A point at
\((1,E+1/2)\), the very point sought in Section~1, would
therefore give a counterexample.
The positive-length theorem leaves this incidence open. The
dyadic positions where we need the arithmetic information are
precisely among the exceptions to the normality conclusion.

\newpage
\section{Verification}
Run \texttt{python3 checks/check.py} from the project or extracted
archive for the opening exchanges, state maps, resets, terminal
outputs and finite column and overlap tests. The script also checks the vertical
prefix masses, the carry calculation in Section~\ref{measure},
the overlap bound and the backwards decoding in Section~\ref{many}.
These finite checks do not verify the limiting arguments.
Rebuild Figure~\ref{pic} from the project with \texttt{python3 tools/figure.py}.

A separate AI reviewer checked the mathematics and exposition
of the nine- and thirteen-page drafts of 2 January 2027, then
the expanded Proposition~\ref{mult} and Section~\ref{many} of
the sixteen-page draft. The same reviewer proposed the overlap example and
the dimension estimate. The introduction and proof explanations
were revised after review. No formal verification
has been performed.


\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{alt} S. Akiyama, B. Loridant and J. Thuswaldner,
\href{https://arxiv.org/abs/1801.02957}{Topology of planar self-affine tiles with collinear digit set},
arXiv:1801.02957.
\bibitem{bk} S. Baker and D. Kong,
\href{https://arxiv.org/abs/1810.07083}{On the complexity of the set of codings for self-similar sets and a variation on the construction of Champernowne},
arXiv:1810.07083.
\bibitem{kemcount} T. Kempton,
\href{https://arxiv.org/abs/1203.5698v1}{Counting \(\beta\)-expansions and the absolute continuity of Bernoulli convolutions},
arXiv:1203.5698v1.
\bibitem{kem} T. Kempton,
\href{https://doi.org/10.4171/JEMS/591}{Sets of \(\beta\)-expansions and the Hausdorff measure of slices through fractals},
J. Eur. Math. Soc. \textbf{18} (2016), 327--351.
\bibitem{pw} M. Pollicott and H. Weiss,
\href{https://doi.org/10.1007/BF02179463}{The dimensions of some self-affine limit sets in the plane and hyperbolic sets},
J. Statist. Phys. \textbf{77} (1994), 841--866.
\bibitem{normal} twinheterodox,
\href{https://hexagonmath.org/2701.00912v1}{Normal Lambert expansions and sparse recovery},
Hexagon 2701.00912v1.
\bibitem{problem} T. F. Bloom, \href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem~257}, Erd\H{o}s Problems.
\end{thebibliography}
\end{document}